\documentclass{amsart}
\usepackage[a4paper,hmargin=0.98in,vmargin=0.94in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools,lmodern,booktabs,xcolor,xurl}\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\usepackage{longtable,array,calc}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\av}{\mathcal A_x}
\newcommand{\ee}{\mathrm e}
\title[Signed sums and the square mean]{Signed Sums and the Square Mean of Additive Bases}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{24 December 2026\quad Preprint\quad \href{https://doi.org/10.5281/zenodo.25606644}{DOI 10.5281/zenodo.25606644}}


\begin{document}
\begin{abstract}
Every asymptotic basis of order \(h\ge3\) represents infinitely many integers in at least \(4h!\) ordered ways. For triples, the integers with at least \(24\) representations alone contribute at least \(8\) to the upper mean square. We prove that the total upper mean square exceeds \(60.01\), even if the missing integers have upper density at most \(10^{-7}\). More generally, for each fixed \(h\ge2\) we obtain a uniform positive gap above \(h!(2h!-\lceil h/2\rceil!\lfloor h/2\rfloor!)\). The proof separates signed tuples with repeated entries from those with distinct entries. Near equality forces a continuous profile for the latter counts, while a combinatorial inequality at two scales excludes that profile. We also prove a finite abelian group inequality and an energy bound for completing an almost-basis.

\end{abstract}
\maketitle
\section{The integer problem}

An order-three basis represents every sufficiently large integer. How much of its total squared representation count must come from integers with at least 24 ordered representations? We show that these integers alone contribute at least eight to the upper mean square. This remains a meaningful constraint when the total upper mean square is finite.

Fix $h\ge2$ and $A\subseteq\mathbb Z_{\ge0}$. Write $r(n)$ for the number of ordered $h$-tuples from $A$ summing to $n$, allowing repetitions. Put
\[
 H=h!,\qquad a=\lceil h/2\rceil,\qquad b=\lfloor h/2\rfloor,\qquad L=a!b!,
 \qquad K=\limsup_{X\to\infty} X^{-1}\sum_{0\le n\le X}r(n)^2.
\]
The problem of Erd\H os \cite{E,R} asks whether $K<\infty$ is possible with $r(n)>0$ for all sufficiently large $n$, for each $h$. Ruzsa \cite{Ru} treated order two. We study constraints on $K$ without assumptions on the geometry or arithmetic structure of $A$.

\paragraph{Large values and their frequency.}
Any infinite set gives infinitely many sums with at least $h!$ ordered representations, by permuting $h$ distinct entries. The question here is how much more is forced by eventual coverage. In order two, Grekos, Haddad, Helou and Pihko \cite{GHHP} and Borwein, Choi and Chu \cite{BCC} study the maximum for complete bases. Konstantoulas \cite{Kon} proves that more than five ordered representations occur infinitely often when the upper density of omissions is below $1/10$. Li and Zhang \cite{LZ} raise this threshold to $7/32$ using the negligible Abel mass of odd counts. Chen \cite{Chen} constructs a complete basis with exactly two ordered representations on a set of density one. Thus the energy on exceptional levels is of interest even for pairs. Our higher-order conclusion also gives a lower bound for the energy on the indicated level set. Two finite cyclic results for pairs are due to S\'andor and Yang \cite{SY} and Tang and Chen \cite{TC}.

\paragraph{Comparison with other moment estimates.}
A finite $B_3$ set has at most one unordered representation per integer. The Chen--Graham bound, in the form recorded in \cite[Theorem 1.4]{RS}, gives $|B|^3\le (4+o(1))N$ for such a set in $[1,N]$. In contrast, covering all sufficiently large integers forces $|A\cap[0,N]|^3\ge (6-o(1))N$ by counting multisets. This comparison rules out uniqueness but does not establish the contribution from counts of at least $24$.

Differences of two blocks occur in the work on $B_h[g]$ sets surveyed in \cite{CRT}. See also \cite{T}. Pliego \cite{Pl} bounds unordered pair multiplicities in a construction covering large integers by three summands. Here the multiplicity and coverage conditions concern the same order. We retain the distinct-tuple contribution through a signed decomposition and an Abel kernel. For finite coverage see \cite{D}. The upper-tail estimates in \cite{WT,Cardi} and the constructions of Cardi and MacKenzie \cite{Cardi,MacK} concern particular bases. In particular $O_h(X\log\log(10X))$ for a constructed basis is compatible with a uniform lower bound for all bases at the linear scale.

\pdfbookmark[2]{Theorem 1}{res1}
\begin{theorem}\label{main}
If $A$ is an asymptotic basis of order $h$, then
\[
 K\ \ge\ H(2H-L).
\]
For $h\ge3$ there is also a bound on the part of the second moment supported on large representation counts,
\[
 \limsup_{X\to\infty}\frac1X
 \sum_{\substack{0\le n\le X\\r(n)\ge4H}}r(n)^2
 \ \ge\ \delta_h:=3H^2-\frac{(3H+L)^2}{4}>0.
\]
In particular infinitely many integers have at least $4H$ ordered representations.
\end{theorem}
For $h=3$ the constants are $H=6$, $L=2$, $H(2H-L)=60$ and $\delta_3=8$.
At mean six, Cauchy--Schwarz gives $36$. For comparison, a heuristic with independent Poisson counts of mean one for unordered distinct triples gives $6^2(1+1)=72$. This model permits omissions. For the integer problem Theorem~\ref{strict} gives $K>60.01$. Whether $K$ can be finite for an order-three basis remains open.
The tail bound in Theorem~\ref{main} concerns energy. A sparse set carrying very large values could account for it. Theorem~\ref{repair} and Corollaries~\ref{integer}--\ref{bridge} address the construction problem directly.

\subsection*{The idea in order three}
Consider an equality $u+v+w=u'+v'+w'$ where the right side permutes three distinct entries on the left. Rewrite it as
\[
 u+v-w'=u'+v'-w.
\]
For two of the six permutations, $w'=w$. For the other four, $w'$ repeats one of $u,v$ and $w$ repeats one of $u',v'$. The latter four contribute to the energy of signed triples with repetitions. We can still recover the square of the mean from signed triples with all entries distinct. This separation allows addition of the two lower bounds.

\paragraph{Relation to bounds on the range.}
S\'andor \cite{Sandor} compares the lower and upper limiting representation counts at order two. Our argument instead starts from a finite upper mean square, which permits an unbounded representation function. The signed estimate below retains the contribution of repeated signed entries even after the mean has been recovered from distinct ones.
\section{The signed decomposition}
Let $(w_j)_{j\in A}$ be nonnegative summable weights. Set $S=\sum w_j^2$ and
$F(\theta)=\sum w_j\ee^{ij\theta}$ on the circle with probability measure $d\theta/(2\pi)$. Write
\[
 G=F^a\overline F^{\,b}=U+V,
\]
where $U$ contains the terms with $h$ pairwise distinct indices and $V$ contains all other terms. This partitions tuples before collecting coefficients. Both series have nonnegative Fourier coefficients.
\pdfbookmark[2]{Lemma 2}{res2}
\begin{lemma}\label{signed}
With the above notation,
\[
 \|F^h\|_2^2\ \ge\ \|U\|_2^2+(H-L)
 \sum_{\substack{(j_1,\ldots,j_h)\in A^h\\ j_i\ {\rm pairwise\ distinct}}}\prod_{i=1}^h w_{j_i}^2 .
\]
\end{lemma}
\begin{proof}
Pointwise $|F^h|=|G|$. Parseval gives $\langle U,V\rangle\ge0$. It remains to count some of the pairs contributing to $\|V\|_2^2$.
Take an ordered tuple of distinct entries, written in blocks $(P,Q)$ of lengths $a,b$, and a permutation $(P',Q')$. Denote the sum of entries in a block by $\sigma$. Then
\[
 \sigma(P)-\sigma(Q')=\sigma(P')-\sigma(Q).
\]
Exactly $L$ permutations preserve the two sets of entries. For every other permutation, $Q'$ contains an entry of $P$ and $Q$ contains an entry of $P'$. Thus both signed tuples belong to $V$. Swapping the second blocks back recovers the original pair, so there is no overcount. The weight of each pair is $\prod_i w_{j_i}^2$. All remaining terms are nonnegative.
\end{proof}

\section{Recovering the mean from distinct signed tuples}
Write $\epsilon=1-x^2$ for $0<x<1$ and $\av f=\epsilon\sum_{n\ge0} f(n)x^{2n}$. For a set $D$ of nonnegative integers, its Abel measure means $\av(D)=\av\mathbf1_D$. In particular $\av(\mathbb Z_{\ge0})=1$. All limits below are as $x\uparrow1$. Let $m=\av r$.
\pdfbookmark[2]{Lemma 3}{res3}
\begin{lemma}\label{abel}
Suppose $K<\infty$. Then $m=O(1)$ and
\[
 \av(r^2)\ \ge\ m^2+(H-L)m-o(1).
\]
If $A$ is an asymptotic basis, then $m\ge H-o(1)$.
\end{lemma}
\begin{proof}
\emph{1. Growth.} For nonnegative $f$, putting $y=x^2$ gives
\[
 \av f=(1-y)^2\sum_{j\ge0} y^j\sum_{n=0}^j f(n).
\]
This is a convex combination of prefix means with weights $(1-y)^2(j+1)y^j$ tending individually to zero. Hence $\limsup\av(r^2)\le K$, and Cauchy--Schwarz gives $m=O(1)$. Put $B(t)=\sum_{j\in A}t^j$. Since $B(t)^h=\sum r(n)t^n$, we have $(1-t)B(t)^h=m$ at $x=\sqrt t$. The mean estimate gives $B(t)=O((1-t)^{-1/h})$.

\emph{2. Repetitions.} Use $w_j=x^j$, so $S=B(x^2)$ and $\epsilon S^h=m$. In the sum of products of squared weights, the repeated tuples have weight at most
$\binom h2 B(x^4)S^{h-2}=O(\epsilon^{-(h-1)/h})$ by specifying an equal pair of positions. After multiplying by $\epsilon$ this tends to zero. This also bounds the Abel measure of the integers with at least one repeated-entry representation. Off this set, positive values of $r$ are multiples of $H$. For a basis, the finitely many uncovered integers have vanishing Abel measure, proving the assertion about $m$.

\emph{3. Distinct terms.} Use $P_x(\theta)=(1-x\ee^{i\theta})^{-1}$. Integrating the geometric series gives $\|P_x\|_2^2=1/\epsilon$. Also $\|P_x\|_1=O(\log(2/\epsilon))$, since $|1-x\ee^{i\theta}|^2=(1-x)^2+2x(1-\cos\theta)$ and $1-\cos\theta\gg\theta^2$ on $[-\pi,\pi]$. With the inner product linear in its first argument, the coefficient of $F^h$ at $n\ge0$ is $r(n)x^n$ and that of $P_x$ is $x^n$. Both vanish at negative frequencies. Parseval therefore gives
\begin{equation}\label{kernelpair}
 \langle F^h,P_x\rangle=\sum_{n\ge0}r(n)x^n\overline{x^n}
       =\epsilon^{-1}\av r=m/\epsilon .
\end{equation}
Now use \eqref{kernelpair} before taking absolute values.
\[
 \frac m\epsilon=\langle F^h,P_x\rangle
 \le\int |G||P_x|
 \le\epsilon^{-1/2}\|U\|_2+\|V\|_\infty\|P_x\|_1 .
\]
Here the integral uses normalized measure. The first inequality uses equality of absolute values, without identifying the two Fourier series.
Again specifying an equal pair,
\[
 \|V\|_\infty\le\binom h2 B(x^2)B(x)^{h-2}=O(\epsilon^{-(h-1)/h}).
\]
Consequently $\sqrt\epsilon\|U\|_2\ge m-o(1)$ and $\epsilon\|U\|_2^2\ge m^2-o(1)$ since $m$ is bounded and nonnegative.

\emph{4. Combination.} Parseval gives $\epsilon\|F^h\|_2^2=\av(r^2)$. Multiply Lemma~\ref{signed} by $\epsilon$ and apply steps 2 and 3.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
If $K=\infty$, removing values below $4H$ subtracts a bounded amount from each normalized second moment. Otherwise Lemma~\ref{abel} gives the first claim immediately. To prove the second one, let $P(z)=(z-H)(z-3H)$. Then
\[
 \av P(r)\ge m^2-(3H+L)m+3H^2-o(1)
 =\left(m-\frac{3H+L}{2}\right)^2+\delta_h-o(1).
\]
For $h\ge3$, $L/H=1/\binom hb\le1/3$, so $\delta_h\ge 2H^2/9$. Below $4H$ the possible positive multiples of $H$ are $H,2H,3H$, all with $P\le0$. The exceptional set from step 2 has vanishing Abel measure and $P$ is bounded on $[0,4H]$. Above or at $4H$ one has $P(r)\le r^2$. The Abel mean of the indicated tail is therefore at least $\delta_h-o(1)$. Step 1 transfers this to a lower bound on the upper prefix mean.
\end{proof}

\subsection*{How many integers may be missing?}
For arbitrary $A$ let $\rho$ be the upper asymptotic density of $\{n\ge0:r(n)=0\}$. For $h\ge3$ the tail bound in Theorem~\ref{main} still holds with right side
\[
                    \delta_h-3H^2\rho.
\]
Indeed the case $K=\infty$ is unchanged. Otherwise apply the convex combination in Step 1 to the indicator of the missing integers. Its Abel mean has upper limit at most $\rho$. The estimate for repetitions still holds, and the only additional positive term below $4H$ that needs attention is $P(0)=3H^2$. Subtract its contribution and transfer the tail bound to prefix means as before. In particular, if $\rho<2/27$, the bound is positive at every $h\ge3$. For triples it is $8-108\rho$. Finitely many integers carrying the tail would give a zero upper mean, so the conclusion is genuinely an infinitely-often assertion.

\paragraph{The order-two comparison.}
For pairs the same method recovers the density threshold of Li and Zhang \cite[Theorem 1]{LZ}. Their Lemma~2 in the preprint version uses a centered second moment under an eventual bound on the counts. Here we can retain the contribution above the threshold without assuming such a bound. In fact,
\[
 \limsup_{X\to\infty}\frac1X\sum_{\substack{0\le n\le X\\r(n)\ge6}}r(n)^2
 \ \ge\ \frac74-8\rho .
\]
For $K=\infty$ this follows on removing the bounded levels. Otherwise take $Q(z)=(z-2)(z-4)$. Lemma~\ref{abel} with $H=2$, $L=1$ gives
\[
 \av Q(r)\ge m^2-5m+8-o(1)=(m-5/2)^2+7/4-o(1).
\]
Below six the positive even levels are zeros of $Q$, the odd levels have vanishing Abel mass by the repetition estimate, and the zero level costs at most $8\rho+o(1)$. For $z\ge6$, $Q(z)\le z^2$. Transfer to prefixes as above. Positivity for $\rho<7/32$ gives the known infinitely-often conclusion. In higher order the corresponding input is divisibility by $h!$ away from repeated entries.

\section{A uniform strict gap on the integers}\label{gapsec}
\pdfbookmark[2]{Theorem 4}{res4}
\begin{theorem}\label{strict}
For every fixed $h\ge2$ there exists $\eta_h>0$, independent of the basis, such that
\[
             K>H(2H-L)+\eta_h.
\]
In particular $K>6+\eta_2$ at order two. For $h=3$ one may take $\eta_3=10^{-2}$, even if the basis assumption is weakened to $\rho\le10^{-7}$.
\end{theorem}
\begin{proof}
Write $\alpha=a/h$, $\beta=b/h$ and $K_0=H(2H-L)$. Thus $\alpha+\beta=1$ and both parameters are strictly positive. Suppose $K\le K_0+\delta$ with $\delta>0$. The point is to make the bounds after taking limits independent of the particular basis. The scale at which an estimate starts to hold may depend on it.

\smallskip
\noindent\emph{Proof plan.} A near-minimal second moment first forces the representation counts to be close to $H$ in weighted mean. We then identify a candidate limit $f$ for the signed counts and control the error in $L^2$. Permutations within the two blocks impose an inequality at scales $X$ and $X/2$. The negative tail of $f$ violates that inequality. Step 4 quantifies the discrepancy for triples. Only the numerical value of the gap depends on that step. The lower bound for the tail in Theorem~\ref{main} uses none of the profile estimates.
\paragraph{1. A near-minimal mean forces a profile.}
Lemma~\ref{abel} and the tangent of $m^2+(H-L)m$ at $H$ give
\[
 H-o(1)\le m\le H+\delta/(3H-L)+o(1).
\]
As $(H-r)_+$ is bounded and supported on an Abel-negligible set by the repetition estimate, $\av|r-H|\le\delta/(3H-L)+o(1)$.

Take real $X\to\infty$, $x=e^{-1/X}$ and weights $w_j=x^j$. On the cell $[n/X,(n+1)/X)$, $n\in\mathbb Z$, let $u_X$ equal the coefficient at frequency $n$ of the distinct signed part $U$. With Lebesgue measure on the real line,
\[
 \|u_X\|_2^2=X^{-1}\|U\|_{L^2(\mathbb T)}^2,\qquad
 \limsup_X\|u_X\|_2^2\le (H^2+\delta)/2.
\]
Indeed $\epsilon X\to2$ and the contribution removed in Lemma~\ref{signed}, after multiplication by $\epsilon$, is at least $(H-L)H-o(1)$.

Use $\widehat u(s)=\int u(t)e^{-ist}\,dt$. Set
\[
 z_X(s)=X^{-1/h}\sum_{j\in A} e^{-(1+is)j/X},\qquad A_0(s)=H/(1+is).
\]
Uniformly on each fixed compact interval,
\[
 |z_X(s)^h-A_0(s)|\le\delta/(3H-L)+o(1),\qquad
 \widehat u_X(s)=z_X(s)^a\overline{z_X(s)}^{\,b}+o(1).
\]
For the first inequality use the absolute Abel estimate at $x'=e^{-1/(2X)}$ and $X(1-e^{-1/X})\to1$. The geometric series divided by $X$ converges uniformly to $(1+is)^{-1}$ there. For the second equality removing repeated tuples costs $O(X^{1-1/h})$ before division by $X$. Integrating along a cell supplies the factor $\int_0^1 e^{-isv/X}\,dv=1+o(1)$.

\paragraph{2. From local Fourier estimates to the full norm.}
Choose the continuous root $z=A_0^{1/h}$ positive at zero. Fix $R>1$ and take $\delta$ small enough that $z_X^h/A_0$ lies in the right half-plane throughout $[-R,R]$ for large $X$. By continuity from zero, $v=z_X/z=r_0e^{i\theta}$ has $|\theta|<\pi/(2h)$. The two numbers $v^a\overline v^{\,b}$ and $v^h$ have the same modulus. Since $|a-b|\le h$, their arguments satisfy $\cos((a-b)\theta)\ge\cos(h\theta)$. Consequently
\[
 |v^a\overline v^{\,b}-1|\le |v^h-1| .
\]
Multiplying by $|A_0|$ gives an estimate with constant one before the vanishing cell errors. It follows that $\sup_{|s|\le R}|\widehat u_X(s)-\widehat f(s)|\le \xi$ eventually, where one may take any fixed $\xi>\delta/(3H-L)$, for example $\xi=2\delta/(3H-L)$, and
\[
 \widehat f(s)=H(1+is)^{-\alpha}(1-is)^{-\beta}.
\]
In measure $ds/(2\pi)$ put $I_R=\int_{|s|\le R}|\widehat f|\,ds/(2\pi)$ and $T_R=\int_{|s|>R}|\widehat f|^2\,ds/(2\pi)$. Plancherel gives $\|f\|_2^2=H^2/2$. The squared Fourier norm of $u_X$ inside the interval is at least $H^2/2-T_R-2\xi I_R$. Subtract this from the full norm bound and estimate the squared difference outside by twice the sum of squares. Thus
\begin{equation}\label{closeness}
 \limsup_X\|u_X-f\|_2^2\le R\xi^2/\pi+\delta+4\xi I_R+4T_R.
\end{equation}
First make $T_R$ small by increasing $R$, then make the remaining terms small by decreasing $\delta$. This order of choices gives any prescribed norm tolerance for every basis satisfying the assumed bound on $K$.

\paragraph{3. An obstruction at two scales.}
Permuting entries within the two blocks partitions the distinct tuples at a given frequency into classes of size $L$, each class having a common weight $w$. At scale $X/2$ that weight is $w^2$. Hence $(\sum Lw)^2\ge L\sum Lw^2$, with countable sums justified by monotone limits. The cell indices for $t$ at scale $X$ and $2t$ at scale $X/2$ coincide. Consequently
\begin{equation}\label{obstruct}
                  u_X(t)^2\ge L u_{X/2}(2t).
\end{equation}

The inverse Fourier transform $f$ is $H$ times the density of the difference of two independent gamma variables of shapes $\alpha,\beta$ and rate one, by the gamma integral and Fourier uniqueness. For $t>0$ this gives
\[
 f(-t)=C e^{-t}\mathbb E(t+Y)^{-\alpha},\qquad
 C=\frac{H}{2^\alpha\Gamma(\beta)},\qquad
 Y\sim\operatorname{Gamma}(\alpha,\text{ rate }2).
\]
Indeed the convolution integral contains $y^{\alpha-1}e^{-2y}(t+y)^{\beta-1}$. By Jensen and monotonicity,
\[
 C e^{-t}(t+\alpha/2)^{-\alpha}\le f(-t)\le C e^{-t}t^{-\alpha}.
\]
For $t\ge1$, it follows that
\[
 Lf(-2t)-f(-t)^2
 \ge C e^{-2t}t^{-\alpha}\big[L(2+\alpha/2)^{-\alpha}-Ct^{-\alpha}\big].
\]
Choose $T\ge1$ making the bracket strictly positive for $t\ge T$. On $I=[-T-1,-T]$ the integral $J=\int_I(Lf(2t)-f(t)^2)\,dt$ is then positive. By \eqref{obstruct} and Cauchy--Schwarz,
\begin{equation}\label{profiletest}
 J\le (L/\sqrt2)\|u_{X/2}-f\|_2+
 (\|u_X\|_{L^2(I)}+\|f\|_{L^2(I)})\|u_X-f\|_2 .
\end{equation}
Choose $\tau>0$ with $(L/\sqrt2+2\|f\|_{L^2(I)}+\tau)\tau<J$. Choose $R$, then $\delta>0$, making \eqref{closeness} strictly less than $\tau^2$. Both errors in \eqref{profiletest} are then below $\tau$ for all sufficiently large $X$, a contradiction. The choices depend only on $h$. This proves the uniform assertion.

\paragraph{4. Quantitative estimates for triples.}
We return to the hypothesis $K\le60+\delta$, now allowing a missing set of upper density $\rho$. We fix
\[
       h=3,\qquad \delta=10^{-2},\qquad \rho\le10^{-7},\qquad
       R=9400,\qquad E=0.00063 .
\]
In this step we will estimate the inner product with the profile directly, then test \eqref{obstruct} against a function supported away from the origin. This keeps the errors linear in the profile discrepancy small.

\smallskip\noindent\textit{4a. The signed error.}
The tangent inequality for $m^2+4m$ at six gives $m\le6+\delta/16+o(1)$. Positive counts below six require repeated entries, whose Abel mass vanishes by Lemma~\ref{abel}. Thus $m\ge6(1-\rho)-o(1)$ and
\begin{equation}\label{absolute}
  \av|r-6|=m-6+2\av(6-r)_+
  \le\delta/16+12\rho+o(1)\le 0.0006262+o(1).
\end{equation}
For $x=e^{-1/X}$ the distinct contribution removed in Lemma~\ref{signed} is at least $4m-o(1)$ after multiplying by $\epsilon$. Since $X\epsilon\to2$,
\[
 \|u_X\|_2^2\le18+A_*+o(1),\qquad A_*=\delta/2+12\rho .
\]
Recall that $\widehat f=6(1+is)^{-2/3}(1-is)^{-1/3}$ and $A_0=6/(1+is)$. Write $d\nu=ds/(2\pi)$ and use the signed measure
\[
 \sigma_X=X^{-1}\sum_{j\ge0}(r(j)-6)e^{-j/X}\,\delta_{j/X},
\]
where $\delta_y$ is unit mass at $y$. By \eqref{absolute} at $x'=e^{-1/(2X)}$ the total variation is at most $E$ for large $X$, and the negative mass is at most $6\rho+o(1)$. The cell and geometric series estimates of Step 1 give, uniformly on $[-R,R]$,
\[
 z_X^3=A_0+\widehat\sigma_X+o(1),\qquad
 \widehat u_X=z_X^2\overline{z_X}+o(1).
\]
The inequalities separating the three constants are
\[
 \frac{\delta}{16}+12\rho \le 0.0006262 < E=0.0006300
 <0.0006382<\min_{|s|\le R}|A_0(s)|=\frac6{\sqrt{1+R^2}} .
\]
The first strict inequality absorbs the vanishing errors in the variation estimate. The second leaves room for the uniform transform error. Thus the ratio $z_X^3/A_0$ has positive real part eventually. Write $v=z_X/A_0^{1/3}=r_0 e^{i\theta}$ continuously from zero. Then $|\theta|<\pi/6$, whence $\cos\theta\ge\cos3\theta$. Comparing squared distances and real parts respectively gives
\[
 |v^2\overline v-1|\le|v^3-1|,\qquad
 \operatorname{Re}(v^2\overline v)\ge\operatorname{Re}(v^3).
\]
Since $\widehat f=A_0^{2/3}\overline{A_0^{1/3}}$, we obtain, uniformly on the interval,
\begin{equation}\label{projection}
 |\widehat u_X-\widehat f|\le E+o(1),\qquad
 \operatorname{Re}(\widehat u_X\overline{\widehat f})
       \ge \operatorname{Re}(z_X^3\overline{A_0})+o(1).
\end{equation}

\smallskip\noindent\textit{4b. Estimating the inner product.}
The conjugate on $A_0$ matters. It produces the positive sine term in
\[
 k_R(t)=\int_{-R}^R e^{-ist}\overline{A_0(s)}\,d\nu
      =\frac6\pi\int_0^R\frac{\cos(st)+s\sin(st)}{1+s^2}\,ds .
\]
For $0\le t\le\pi/R$ the sine term is nonnegative and the cosine integral to infinity is $(\pi/2)e^{-t}$ with discarded absolute tail at most $1/R$. For $t\ge\pi/R$ the full symmetric integral is $6e^{-t}$. For $t>0$ the two omitted tails are conjugate, so
\[
 k_\infty(t)-k_R(t)=\frac6\pi\operatorname{Re}
     \int_R^\infty \frac{e^{-ist}}{1-is}\,ds .
\]
Integrate the exponential by parts on $[R,M]$. The boundary term at $M$ tends to zero and $|(d/ds)(1-is)^{-1}|=(1+s^2)^{-1}$. Hence
\[
 |k_\infty(t)-k_R(t)|\le \frac6{\pi t}\left((1+R^2)^{-1/2}+\int_R^\infty\frac{ds}{1+s^2}\right)
 \le \frac{12}{\pi Rt}.
\]
For $\pi/R\le t\le1$ this is at most $12/\pi^2<6/e$, and for $t\ge1$ it is at most $12/(\pi R)$. Consequently
\[
             k_R(t)\ge-12/(\pi R)\quad(t\ge0),\qquad
             |k_R(t)|\le6\operatorname{arsinh}(R)/\pi<24.
\]
The second bound follows by integrating the modulus, since $\operatorname{arsinh}(9400)<10$. Fubini gives
\[
 \operatorname{Re}\int_{-R}^R\widehat\sigma_X\,\overline{A_0}\,d\nu
   =\int k_R\,d\sigma_X
   \ge -\frac{12E}{\pi R}-24(6\rho)+o(1).
\]
We used the lower bound for $k_R$ on the positive part of the measure and its absolute bound on the negative part. Set
\[
  B_*=\frac{12E}{\pi R}+144\rho,\qquad
  T=\int_{|s|>R}|\widehat f|^2\,d\nu\le\frac{36}{\pi R}.
\]
Since $|\widehat f|=|A_0|$ and $\|f\|_2^2=18$, the second inequality in \eqref{projection} gives
\[
 \operatorname{Re}\int_{-R}^R\widehat u_X\overline{\widehat f}\,d\nu
 \ge18-T-B_*+o(1).
\]
The low-frequency squared norm of $u_X$ is at least $18-T-2B_*+o(1)$ by nonnegativity of the squared difference there. Hence its high-frequency squared norm is at most $A_*+T+2B_*+o(1)$. For the full inner product subtract at most $\sqrt T\sqrt{A_*+T+2B_*}+o(1)$ by Cauchy--Schwarz on the complement. Expanding $\|u_X-f\|_2^2$ now gives
\begin{equation}\label{distance}
 \limsup_X\|u_X-f\|_2\le \sqrt{A_*+T+2B_*}+\sqrt T
                       <0.080+0.035=0.115 .
\end{equation}
For the last inequality, $\pi>3.14$ gives $T<0.00122$, $B_*<0.000015$, and $A_*+T+2B_*<0.0064$. The direct inner product estimate avoids the term proportional to $RE^2$ in \eqref{closeness}.

\smallskip\noindent\textit{4c. Testing two scales.}
Let $\phi$ vanish outside $[0.95,4]$, equal one on $[1.15,3.5]$, and be linear on both intervening intervals. Put $F_-(t)=f(-t)$ for $t>0$. The transform of a gamma density of shape $\alpha$ and rate one is $(1+is)^{-\alpha}$. Convolution with the reflected density of the other shape gives
\[
 F_-(t)=C e^{-t}\mathbb E(t+Y)^{-2/3},\qquad
 C=\frac6{2^{2/3}\Gamma(1/3)},\qquad Y\sim\operatorname{Gamma}(2/3,\text{ rate }2).
\]
Here $1.410<C<1.412$, as established in Step 4d. For $t\ge0.95$,
$F_-(t)\le0.58e^{-(t-0.95)}$ and $|F_-'(t)|\le1.71F_-(t)$ by differentiation of the expectation. Set $g_1(t)=\phi(t/2)$ and $g_2(t)=\phi(t)F_-(t)$, extended by zero. Integration of the ramps gives $\|\phi'\|_2^2=7$ and $\|\phi\|_2^2=3.05-2(0.7)/3$. Consequently
\[
\begin{array}{c|ccc}
 &\|g\|_2&\|g'\|_2&\int|\widehat g|\,d\nu\\\hline
 g_1 &<2.33&<1.88&<2.10\\
 g_2 &<0.42&<2.26&<0.98
\end{array}
\]
For $g_2$ use $0.58\sqrt7+1.71(0.42)<2.26$. For the last column Cauchy--Schwarz and Plancherel give, for $\lambda>0$,
\[
 \left(\int |\widehat g|\,d\nu\right)^2
 \le\int(\lambda^2+s^2)|\widehat g|^2\,d\nu
       \int\frac{d\nu}{\lambda^2+s^2}
 =\frac{\lambda^2\|g\|_2^2+\|g'\|_2^2}{2\lambda}.
\]
Minimize $(\lambda^2\|g\|_2^2+\|g'\|_2^2)/(2\lambda)$. Thus for $e_X=u_X-f$,
\[
 \limsup_X\left|\int e_X(-t)g(t)\,dt\right|
 \le E\int|\widehat g|\,d\nu+0.115\|g'\|_2/R.
\]
Indeed the high-frequency norm of $\widehat g$ is at most $\|g'\|_2/R$. Apply \eqref{obstruct} to $-t$ and expand the square. The half-scale term $2\int\phi(t)e_{X/2}(-2t)\,dt$ becomes $\int g_1(t)e_{X/2}(-t)\,dt$. Specifically,
\[
 J\le 2\int g_2(t)e_X(-t)\,dt-\int g_1(t)e_{X/2}(-t)\,dt
                 +\int\phi(t)e_X(-t)^2\,dt,
\]
where $J$ denotes the integral on the left of \eqref{phitest} below. Since $0\le\phi\le1$, \eqref{distance} bounds the quadratic error. The two linear terms cost at most $(2\cdot0.98+2.10)E$ on the interval and $(2\cdot2.26+1.88)0.115/R$ outside it in the limit. Thus
\begin{equation}\label{phitest}
 J=\int_{0.95}^4\phi(t)(2F_-(2t)-F_-(t)^2)\,dt
 \le 0.115^2+4.06E+6.40(0.115)/R <0.01587 .
\end{equation}

\smallskip\noindent\textit{4d. A lower bound by rational arithmetic.}
Since $\mathbb E Y=1/3$ and $\mathbb E Y^2=5/18$, Jensen gives $F_-(2t)\ge C e^{-2t}(2t+1/3)^{-2/3}$. With $Z=Y/(t+Y)$, Cauchy--Schwarz gives
$\mathbb E Z\ge(\mathbb E Y)^2/\mathbb E[Y(t+Y)]=6/(18t+15)=z(t)$.
For $0\le Z\le1$, Taylor's theorem and continuity give $(1-Z)^{2/3}\le1-2Z/3-Z^2/9$. Taking expectations, use $\mathbb E Z^2\ge(\mathbb E Z)^2\ge z(t)^2$ and $\mathbb E Z\ge z(t)$. Both nonconstant coefficients are negative, so these lower estimates give the required upper bound
\[
 F_-(t)\le C e^{-t}t^{-2/3}p(z(t)),\qquad p(z)=1-2z/3-z^2/9 .
\]
For a cell $[a,b]\subset[0.95,4]$ in either uniform mesh below, put
\[
 K_{ab}=2(2+1/(3a))^{-2/3}-1.412\,p(z(b))^2a^{-2/3},\quad
 m_{ab}=\min\{1,5(a-0.95),2(4-b)\}.
\]
Factor $Ce^{-2t}t^{-2/3}$ out of the lower bound on $2F_-(2t)-F_-(t)^2$. The first remaining term increases in $t$. The magnitude of the subtracted term is at most its displayed bound by monotonicity of $p(z(t))$ and $t^{-2/3}$ separately. Every $K_{ab}$ is positive on both grids. The cell therefore contributes at least
\[
 m_{ab}\,1.410\, b^{-2/3}K_{ab}\,(e^{-2a}-e^{-2b})/2 .
\]
Use the degree-41 lower and degree-40 upper Taylor polynomials for $e^{-x}$ at zero. For $x^{-2/3}$ bracket it by consecutive multiples $u,v$ of $10^{-7}$ satisfying $u^3x^2\le1<v^3x^2$. The substitution $t=u^3$ in the gamma integral gives
\[
 \Gamma(1/3)=3\int_0^2 e^{-u^3}\,du+3\int_2^\infty e^{-u^3}\,du.
\]
Integrate the two Taylor polynomials on the first interval. The second integral including its factor three is at most $\tfrac34\int_2^\infty u^2 e^{-u^3}\,du=e^{-8}/4$. This brackets $\Gamma(1/3)$ between $2.67886$ and $2.67895$. If $P_j(x)=\sum_{i=0}^j(-x)^i/i!$, the lower bound actually summed for the exponential integral is $(P_{41}(2a)-P_{40}(2b))/2$. Each mesh includes both ramp endpoints and both plateau endpoints. The supplementary file \texttt{window.py} checks every cell by rational arithmetic. The displayed totals are rounded down.
\[
\begin{array}{lrr}
\toprule
\text{Mesh}&\text{Cells}&\text{Certified lower bound for }J\\
\midrule
1/100&305&0.01690570\\
1/200&610&0.01706157\\
\bottomrule
\end{array}
\]
Either lower bound contradicts \eqref{phitest}. This proves the claim for triples.

\end{proof}

\paragraph{Stability in other orders.}
For each fixed $h$ some positive missing density is admissible in Theorem~\ref{strict}, possibly after decreasing $\eta_h$. Here are the changes. For $K\le K_0+\delta$ the upper tangent bound on $m$ is unchanged. Now $m\ge H(1-\rho)-o(1)$ and
\[
 \av|r-H|=m-H+2\av(H-r)_+
   \le \delta/(3H-L)+2H\rho+o(1).
\]
Thus Step 2 uses a uniform Fourier error $C_h'(\delta+\rho)$ on the fixed interval. In the squared norm bound of Step 1 replace $\delta$ by $\delta+H(H-L)\rho$, because this is the extra cost of the smaller lower bound on the distinct contribution. The same replacement applies to the isolated $\delta$ in \eqref{closeness}. The profile test itself is unchanged. Choose the tolerance and cutoff as before, then choose both parameters sufficiently small and positive.

At order three the explicit allowance in Step 4 is $\rho\le10^{-7}$. The larger tolerance $2/27$ applies to the tail assertion alone.

\section{Finite blocks}
Let $A$ have size $k$ in a finite abelian group of order $N$. Let $E_h=\sum_g r(g)^2$ and $(k)_h$ count ordered tuples with all entries distinct. Define $\Phi_L(t)=t^2+\rho(L-\rho)$ where $\rho=t-L\lfloor t/L\rfloor$.
\pdfbookmark[2]{Theorem 5}{res5}
\begin{theorem}\label{finite}
For every such $A$,
\[
 E_h\ \ge\ (H-L)(k)_h+N\Phi_L\big((k)_h/N\big).
\]
For $h=3$ the first term $4(k)_3$ may be replaced by $4k^3-3k^2$.
\end{theorem}
\begin{proof}
Exchange the two negative blocks as in Lemma~\ref{signed}. This is a bijection from ordinary equal-sum pairs to equal signed-sum pairs in any abelian group. The distinct signed counts are multiples of $L$ with total $(k)_h$. Their sum of squares is at least $N\Phi_L((k)_h/N)$ by Jensen, since $\Phi_L$ linearly interpolates the square function at multiples of $L$.

For the first term, count ordinary pairs with identical multisets. Of these, exactly $L(k)_h$ have both signed tuples distinct within themselves. Indeed, for these pairs the equality of multisets implies equality of the formal signed multiplicity vectors
$\mathbf 1_P-\mathbf 1_{Q'}=\mathbf 1_{P'}-\mathbf 1_Q$.
If both signed tuples have distinct entries, their positive and negative supports recover the blocks as sets, so $P=P'$ and $Q=Q'$ as sets and all original entries are distinct. Conversely those choices work. The remaining multiset pairs are disjoint from the preceding Jensen count. There are at least $H(k)_h-L(k)_h$ of them. For $h=3$ the total number of multiset pairs is $36\binom k3+9k(k-1)+k$ by multiplicity type. Subtracting $2(k)_3$ proves the refinement.
\end{proof}

For $N\to\infty$ with $k^h/N=m=O(1)$, the estimate reads
\[
 E_h/N\ge (H-L)m+\Phi_L(m)-o(1).
\]
For a basis, $\binom{k+h-1}h\ge N$ forces $m\ge H-o(1)$. In particular an order-three basis has $E_3/N\ge60-o(1)$. This conclusion also holds without the boundedness condition by $E_h/N\ge m^2$ on subsequences with $m\to\infty$.
This is an asymptotic estimate. In $\mathbb Z/16\mathbb Z$, the set $\{0,1,4,5\}$ covers with $E_3/16=25$. In $(\mathbb Z/4\mathbb Z)^2$, the set $\{(0,0),(1,0),(0,1),(3,3)\}$ covers with $E_3/16=19$. Both values follow by listing the $64$ ordered triples.
The tail bound of Theorem~\ref{main} holds with a lower limit in finite groups. Indeed at bounded $m$ only $O_h(k^{h-1})=o(N)$ targets admit a repeated tuple, and the same polynomial argument applies. On a subsequence with $m\to\infty$, the targets with $r(g)<4H$ contribute at most $16H^2$ to $E_h/N$. Cauchy--Schwarz therefore leaves at least $m^2-16H^2$ in the tail. Any subsequence violating the claimed lower limit would have bounded $m$, a case already excluded.

\section{Completing an almost-basis}

The next result goes in the constructive direction. In a group of order $N$, a bounded normalized energy allows a budget of order $N^{1/h}$ new points. Arbitrary missing targets up to that scale can always be supplied.

\pdfbookmark[2]{Theorem 6}{res6}
\begin{theorem}[Repair of prescribed targets]\label{repair}
Let $T$ be a set of $s$ prescribed elements in a finite abelian group of order $N$. There exists a set $B$ of at most $hs$ elements with $T\subseteq hB$ and
\[
 E_h(B)\le C_h(s^h+s^{2h}/N).
\]
Consequently a set with $E_h(A)=O(N)$ and at most $O(N^{1/h})$ omissions can be enlarged to a basis with $E_h(A\cup B)=O(N)$. For $s=o(N^{1/h})$ the energy increase is $o(N)$.
\end{theorem}
\begin{proof}
For each $t\in T$, sample an ordered $h$-tuple uniformly among tuples of sum $t$, independently over targets. Each coordinate is uniform because the other $h-1$ coordinates have $N^{h-2}$ completions after the given coordinate is fixed. Let $B$ be the set of sampled entries, and retain all $hs$ labels for an upper bound on its energy.

Expand the energy as the number of assignments of labels to $2h$ positions satisfying one equal-sum equation. If any target label occurs exactly once among the $2h$ positions, condition on all the other targets' tuples. One uniform coordinate then has coefficient $1$ or $-1$. The conditional probability of equality is $1/N$. This class contributes at most $(hs)^{2h}/N$ in expectation.

Every remaining assignment uses at most $h$ target labels. For $s\ge1$ there are at most $s^h(h^2)^{2h}$ such assignments by listing $h$ targets with repetitions and choosing a list entry and a coordinate for each position. Bound each probability by one. Some realization meets the expectation bound, and the empty target set is immediate.

Finally $E_h(A\cup B)^{1/(2h)}\le E_h(A)^{1/(2h)}+E_h(B)^{1/(2h)}$. Indeed replacing the union indicator by the sum of indicators increases all representation counts weakly. Parseval and the triangle inequality in Fourier $L^{2h}$ give the displayed assertion. This argument also holds for finite sets of integers using the circle.
\end{proof}

\pdfbookmark[2]{Corollary 7}{res7}
\begin{corollary}[Integer repair]\label{integer}
Suppose $K<\infty$ and $\#([1,X]\setminus hA)=O(X^{1/h})$. Then one can enlarge $A$ to an asymptotic basis with finite upper mean square. With $o(X^{1/h})$ omissions the upper mean square can be kept unchanged.
\end{corollary}
\begin{proof}
For each large dyadic $Y$ take the missing integers in $[Y,2Y)$. For each such $t$, take the first $h-1$ entries independently and uniformly in $[Y/(3h),Y/(2h)]\cap\mathbb Z$. Choose the last entry to make the sum $t$. It is at least $Y-(h-1)Y/(2h)=Y(h+1)/(2h)>Y/2$ and at most $t<2Y$. Every entry lies in $[Y/(3h),2Y]$ and every atom has probability $O_h(1/Y)$, including for the last entry by conditioning on all but one of the first entries. The singleton argument now gives a repair $B_Y$ with $E_h(B_Y)=O(Y)$, or $o(Y)$ in the second case.

Only $Y\le3hX$ can contribute below $X$. The union inequality and geometric summation yield $E_h((\bigcup B_Y)\cap[0,X])=O(X)$, respectively $o(X)$. For the little-oh assertion take a uniform small bound on all sufficiently large scales and separate the finite initial segment. Also $E_h(A\cap[0,X])=O(X)$ by summing up to $hX$. In the expansion of the enlarged representation function the mixed term with $j\ge1$ repair slots has $\ell^2$ norm at most
\[
 E_h(A\cap[0,X])^{(h-j)/(2h)}
 E_h((\bigcup B_Y)\cap[0,X])^{j/(2h)}
\]
by Parseval and H\"older, with one term for each placement of the slots. Indeed first remove old elements from the repair set and restrict both sets to $[0,X]$. With $D$ the resulting repair set and $C=A\cap[0,X]$, the extra count $v$ on the prefix satisfies
\[
 \|v\|_2\le \sum_{j=1}^h\binom hj
 \left(\int|\widehat{1_C}|^{2(h-j)}|\widehat{1_D}|^{2j}\right)^{1/2}.
\]
Apply H\"older with exponents $h/(h-j)$ and $h/j$ for $j<h$, and the energy identity alone at $j=h$. The displayed bound above each term gives $O(\sqrt X)$ in total, or $o(\sqrt X)$ in the second case. The change in the squared norm is nonnegative and at most $2\|r\|_2\|v\|_2+\|v\|_2^2$. Since $\|r\|_2=O(\sqrt X)$, division by $X$ gives the claims, including equality of upper means in the second case.
\end{proof}

\pdfbookmark[2]{Corollary 8}{res8}
\begin{corollary}[A six-dimensional target]\label{bridge}
Suppose $1<\lambda\le p_{j+1}/p_j\le\Lambda$ along an infinite sequence of primes. If $A_j\subseteq\mathbb F_{p_j}^6$ has $E_3(A_j)=O(p_j^6)$ and misses only $O(p_j^2)$ targets under threefold addition, the order-three case of the integer problem has a positive answer.
\end{corollary}
\begin{proof}
The digit argument adapts \cite[Section~12]{Sharp}. We give the details for six digits and three summands. First apply Theorem~\ref{repair}. Write $p=p_j$ and $P=p^6$. Lift each vector to the integer in $[0,P)$ with those six base-$p$ digits, least significant first. The resulting set $D$ has integer energy $O(P)$. Write $s_i$ for the raw sum in digit $i$, $d_i$ for the corresponding output digit and $c_i$ for its incoming carry. Then
\[
 c_0=0,\qquad s_i+c_i=d_i+pc_{i+1},\qquad
 s_i\equiv d_i-c_i\pmod p\quad(0\le i<6).
\]
Only $c_1,\ldots,c_5$ vary among the incoming carries, each in $\{0,1,2\}$. Thus two equal integer sums with the same incoming pattern give the same vector sum. To see the loss explicitly, split each integer representation count according to its carry pattern and square using Cauchy--Schwarz. Summing the resulting within-pattern counts gives a subset of the vector collisions, so this bounds the integer energy by $3^5$ times the vector energy.

For $9P\le n<9p_{j+1}^6$, write $n=dP+w$ with $0\le w<P$. Choose three vectors whose sum is the digit vector of $w$. The three lifts sum to $w+J$, where $J=\sum_{i=0}^5 k_i p^{i+1}$ with $k_i=\lfloor s_i/p\rfloor\in\{0,1,2\}$. These six raw quotients are distinct in purpose from the five incoming carries above. In particular $0\le J\le4P$. Shift two lifts by $P$ each and the third by $(d-2)P-J$. Every shift is at least $P$. There are boundedly many choices since $d<9\Lambda^6$. The union of all these translates at this scale has energy $O_{\Lambda}(P)$. Taking the union over scales gives an asymptotic basis. Only scales $P\le X$ contribute below $X$, and the sum of their sixth roots of energy is $O_{\lambda,\Lambda}(X^{1/6})$ by geometric growth.
\end{proof}

\section{Finite examples of the energy and repair bounds}
The first table tests the finite-group inequality on complete bases. The second measures the work left to a repair after taking a structured union. The accompanying files \texttt{bases.json} and \texttt{patches.txt} specify the points, so both tables can be checked without reproducing the search.
\subsection*{Unrestricted bases}
Local search in $\mathbb F_p^3$ replaces a point by subtracting a pair of retained points from a missing target. The search favors candidates recovering many missing targets. The resulting sets were checked by enumeration of all ordered triples. These give upper bounds on minimum basis sizes. No optimality is asserted.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$p$ & $k$ & $\min r$ & $\max r$ & $E_3$ & $E_3/p^3$\\
\midrule
5&10&1&21&10\,324&82.59\\
7&16&1&30&60\,148&175.36\\
11&29&1&51&539\,879&405.62\\
13&36&3&60&1\,198\,422&545.48\\
17&50&3&72&3\,734\,552&760.14\\
\bottomrule
\end{tabular}
\end{center}
At $p=5$ the largest count is $21<24=4H$. The tail assertion is asymptotic.

\subsection*{Two coordinate systems}
Write $V=\{(x,y,x^2,xy,y^2,x^2y):x,y\in\mathbb F_p\}$ and let $R$ move the last coordinate to the first, shifting the others to the right. For $A=V\cup(-V)\cup R(V)\cup(-R(V))$, exact enumeration gives
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
$p$ &5&7&11&13&17&19\\
\midrule
$|A|$&93&189&477&669&1\,149&1\,437\\
$|\mathbb F_p^6\setminus 3A|$ &0&8&68&208&1\,104&2\,148\\
$|B|$ added &0&2&8&18&50&75\\
$|\mathbb F_p^6\setminus 3(A\cup B)|$ &0&0&0&0&0&0\\
$E_3(A\cup B)/p^6$ &3435.93&4358.01&5109.30&5524.80&6151.81&6463.19\\
\bottomrule
\end{tabular}
\end{center}
To construct the added set $B$, start with $C=A$. Sample a hole $t$ and two entries $u,v\in C$, and test $z=t-u-v$. Among 2,048 trials choose a $z$ maximizing the number of current holes in $z+C+C$, stopping early if it covers all of them. Adjoin $z$ and update the full triple counts, including triples using $z$ twice and three times. Each step fills at least one hole. This greedy procedure is separate from the random triples in Theorem~\ref{repair}. Its energy is checked by enumeration for the displayed sets only.

For $p=19$, all $47\,045\,881$ targets have a representation after adjoining the $75$ points. The final energy is $304\,066\,663\,578$. Every initial and final count was computed by integer enumeration with multiplicity $1,3$ or $6$ according to the equality pattern. The data supplement includes the added vectors and a numerical cross-check by Fourier convolution.

For this particular $A$ the energy hypothesis in Corollary~\ref{bridge} holds uniformly for $p>3$. Here are the details. The Fourier coefficients of $V$ are complete exponential sums with phase
\[
 c x^2y+d x^2+e xy+f y^2+g x+j y.
\]
For $cf\ne0$ complete the square in $y$. The resulting Gauss sum of modulus $\sqrt p$ multiplies a quartic sum with leading coefficient $-c^2/(4f)$, of modulus at most $3\sqrt p$ by the additive Weil bound \cite{LN}. For $c\ne0=f$ summing first in $y$ leaves at most two choices of $x$, giving modulus at most $2p$. When $c=0$ a rank-two quadratic gives modulus $p$. There are $O(p^2)$ rank-one quadratic parts, since $4df=e^2$. Each has only $p$ linear parts vanishing on the radical. For these the modulus is $p^{3/2}$ by a one-variable Gauss sum, and otherwise it is zero. The zero quadratic part contributes only at the trivial character, giving $p^2$. Thus the sum of sixth powers of moduli is $O(p^{12})$. Dividing by $p^6$ and using the union inequality proves the assertion.

For $p=13,17,19$ the unpatched missing proportions are approximately $4.31$, $4.57$, $4.57$ times $10^{-5}$. A fixed positive missing proportion would be too large for the repair criterion. In increasing prime order the ratios of holes to $p^2$ are $0$, $0.16$, $0.56$, $1.23$, $3.82$, $5.95$ to two decimal places. Boundedness of this ratio along a sequence as in Corollary~\ref{bridge} would suffice. These examples test a change of coordinate system beyond a common quadratic projection. Finite omissions give no asymptotic lower bound for arbitrary rotations. Neither table supplies a family with complete coverage and uniformly bounded normalized energy as the fields grow.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research.

\end{document}